%% file: XVII.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\zz}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CC}{\mathbb C}

\newcommand{\End}{\operatorname{End}}

\title[Integral volumes and lower powers]{Integral determinant tensors, contractions and lower powers of K3 surfaces}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
Fix a primitive sublattice $D$ of a unimodular symmetric lattice $H$
over $\zz_\ell$. Put $m=\operatorname{rank}D^\perp$ and let $B$
be the Gram matrix on $D$. From integral special orthogonal
invariants in at most $m$ positions we form arbitrary tensor
products and contractions. We compute the image in the top exterior
power of $H$ at every prime. For unit norm ideal on
$D^\perp$ the multiplier is $m!\det B$. Two divided
volumes can give a necessary second generator in even rank.
At two the distinction between scale and norm is essential.
We also compute the image after a final integral map that
need not split the fixed and moving lattices integrally.
For K3 surfaces the obstruction gives unbounded denominators
for expressions in lower powers. We specify the additional
geometric input for finite quotients of algebraic classes and
give an application on rank-seven and rank-eight quadratic loci.
\end{abstract}
\maketitle
\tableofcontents
\section{Which integral question?}
A volume in an orthogonal representation is exceptional among
the invariant tensors because it changes sign under reflection.
Suppose a direction becomes algebraic in a variation of Hodge
structure. The old volume can then be written rationally as
that direction times a smaller volume. An integral expression
may become expensive even if every class in sight is algebraic
over $\Q$. We ask whether introducing arbitrarily many
intermediate variables and contracting them can remove this
cost.

A precise distinction is essential. For a free module $H$ of
rank $r$ let $w_j:H^{\otimes j}\to\bigwedge^jH$ be the quotient
sending a simple tensor to the wedge in the same order.
The map in the opposite direction $i_j$ is the signed sum
over all permutations. Then $w_j i_j=j!$. We measure a
coefficient in $\bigwedge^r H$ using $w_r$, without inverting
a factorial. We distinguish three inputs throughout.
\begin{enumerate}
\item The saturated integral lattice of rational invariant tensors.
\item The integral classes of algebraic cycles.
\item The submodule generated by operations on a specified
set of powers.
\end{enumerate}
Only the first input gives an equality of ideals below. For
cycles the calculation gives divisibility, which is enough for
a lower bound. No assertion about the integral Hodge conjecture
is needed.

\paragraph{Context and priority.}
Orthogonal pairings, the determinant and their diagrammatic
relations belong to classical invariant theory. See Weyl
\cite{Weyl} and Lehrer--Zhang \cite{LZ}. In the K3 setting,
Zarhin \cite{Za} determines the group used below. Varesco
\cite[Theorem 2.16]{Va} treats the exceptional classes and
the reduction of the rational Hodge question to volumes.
The distinction between a supplied cycle list, its saturation
and the integral cycle image is explicit in
\cite[\S12.2]{Lists}. The question here concerns the exact
image of a bounded input length under \emph{unbounded} integral
operations, allowing a nonsplit integral inclusion of the fixed
lattice. Theorem A of \cite{Osp} proves saturation for partial
matching tensors through the complementary rank in an even
unimodular lattice, and Theorem D isolates the first determinant
quotient. The norm-ideal calculation and its Pfaffian correction
were announced in \cite{White}. We use and prove the local
input statements needed here, explicitly crediting both
arguments. The output problem is different. We allow any
number of contractions of those saturated inputs and take
the exterior image in length $m+k$. In particular the two
isolated vertices in Theorem~\ref{scale} can change the answer.
We give the lattice calculation independently of
any Hodge conjecture. Our geometric application separates the
individual jumping fibres of Floccari \cite{Flo} from the uniform
input available using the quadratic-locus preprint \cite{OAI}.
For a second way to supply exactly the uniform input,
the companion study on elliptic Chow projectors
\cite{Fifteen}, Theorem 12.1 and Corollary 15.2, constructs
a comparison with curves and recovers the self-power
statement on the same quadratic locus. Using that argument
requires checking its common geometric comparison. The
lattice results here use neither route. We make no priority
claim for the rational volume, the
orthogonal diagram relations or the use of a Pfaffian in
characteristic two.

\section{The integral image}
Let $R=\zz_\ell$, $K=\Q_\ell$ and put a bar over reduction
to $\F_\ell$. Let $H$ be free of rank $r=m+k$ with a unimodular
symmetric bilinear form $b$, $m\ge2$, $k\ge1$. Let
$D=\sum_{a=1}^k R d_a$ be primitive of rank $k$, with
$B=(b(d_a,d_b))$ nonsingular over $K$. Put
$T=D^\perp\subset H$. The algebraic group $G=\mathrm{SO}(T_K)$
acts on $H_K$ by the identity on $D_K$. We emphasize that
$D+T$ need not equal $H$. Here primitive means that the
quotient by $D$ is torsion free. Unimodularity means that
$b$ induces an isomorphism with the dual lattice. A
subscript $K$ denotes scalar extension. We write $v_\ell$
for the valuation with $v_\ell(\ell)=1$. The scale ideal
of $T$ is generated by $b(x,y)$ with $x,y\in T$, its norm
ideal by $b(x,x)$ with $x\in T$. These ideals agree away
from two by polarization.

For each $j\le m$ allow all elements of
\[
       I_j=H^{\otimes j}\cap(H_K^{\otimes j})^G.
\]
Take the $R$-linear closure under tensor product, permutation
and contraction of two positions by $b$. Keep $r$ free
positions and apply $w_r$. In a generator $\omega$ of
$\bigwedge^r H$ denote the resulting ideal by $J_m(H,D)$.
There is no bound on the number of inputs. There is no
operation of division or saturation after forming products.

\begin{theorem}\label{main}
Assume $\bar T$ contains $\lfloor m/2\rfloor$ mutually
orthogonal vectors with nonzero norms for the reduced form.
Then
\[
                   J_m(H,D)=m!\det(B)R .
\]
At an odd prime the hypothesis is equivalent to residual
rank at least $\lfloor m/2\rfloor$. In particular it holds if
$k\le\lceil m/2\rceil$. With all input lengths strictly below
$m$ the image is zero.
\end{theorem}
Indeed $T$ is the kernel of the surjection $H\to D^*$
induced by $b$, so reduction gives
$\bar T=\bar D^\perp$. Its radical has dimension at most $k$.
Diagonalization proves the stated rank assertion at odd primes.

Fix a basis of $H$ of wedge $\omega$, write $A$ for its Gram
matrix, and let $P$ be the inverse form tensor in $H^{\otimes2}$.
Write $\Omega=i_r(\omega)$. Form the $m$-tensor
\[
 L=(d_1^\flat\otimes\cdots\otimes d_k^\flat\otimes
      1^{\otimes m})(\Omega),\qquad d_a^\flat=b(d_a,-).
\]
As the $k$ covectors are part of a basis of $H^*$, the result
is $i_m$ of a generator of $\bigwedge^m T$, up to sign.
In particular $L$ is primitive even at primes dividing $m!$.

\begin{lemma}\label{saturation}
Under the hypothesis of Theorem~\ref{main}, a basis of $I_j$
consists of partial pairings, with $P$ at each pair and a
label $d_a$ at each singleton, together with $L$ if $j=m$.
\end{lemma}
\begin{proof}
Over $K$ expand $H_K=D_K\perp T_K$. A tensor in $T_K$
of length at most $m$ fixed by $G$ is spanned by inverse
pairings and, only at length $m$, the alternating volume
\cite{Weyl,LZ}. One can apply the characteristic-zero result
after scalar extension since invariants are kernels of linear
equations. Replace the inverse pairing of $T_K$ by
$P-\sum(B^{-1})_{ab}d_a\otimes d_b$. This proves rational
spanning, allowing denominators at this stage only.

Suppose there is a relation among the listed tensors modulo
$\ell$. Consider the greatest positive number of pairs
remaining in a term of the relation. For a specified matching
of that size put the same covector $b(t,-)$ at the two
positions of each pair, using a different orthogonal vector
$t$ of nonzero norm for each pair. Put extensions of the dual
basis of $\bar D$ at the singleton positions to test their
labels. Each paired position must meet another paired position
in the term being evaluated, since a singleton there gives
zero and there are at most that many pairs. Orthogonality
forces exactly the prescribed matching. The volume evaluates
to zero by repetition, also in characteristic two. The chosen
coefficient is multiplied by a unit. This eliminates all terms
with pairs by descending induction.

If $L$ occurs, some $t\in\bar T$ has nonzero norm, so
$b(t,-)$ annihilates $\bar D$ but restricts nontrivially to
$\bar T$. Complete that restriction to a dual basis of $\bar T$
and lift the other covectors to $\bar H^*$. Evaluation kills
the singleton terms and is nonzero on $L$. The remaining
singleton tensors are independent by primitivity. Thus the
list is independent after reduction. If a rational expression
for an integral invariant required a denominator, multiplying
by the smallest clearing power of $\ell$ and reducing would
contradict this independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Expand each input by Lemma~\ref{saturation}. The operations
are now sums of contractions of $P,d_a,L$. Since $P$ is the
inverse of $b$, a chain of pairings transmits its two ends
and a closed chain contributes $r$. A free pair $P$ is
symmetric and dies on wedging. Two contracted labels give
entries of $B$. A label meeting $L$ gives zero since all
its legs are in $T$. Thus a nonzero top exterior image
requires precisely $k$ free, distinct labels and $m$ open
positions coming from volumes contracted among themselves.
Indeed over $K$ more than $k$ labels or more than $m$
remaining positions in $T_K$ give zero.

To track integrality in this last step work temporarily in
an orthonormal basis of $T$ over an algebraic closure. Write
$L=c\,\epsilon$ for the signed alternating tensor in that basis.
We have
\[
                c^2=\det A\det B.
\]
For example evaluate the norm of $L$ by extending the $d_a$
by the chosen orthonormal basis. The change of volume has
squared factor $\det A/\det B$, while contracting the first
$k$ slots contributes $\det B$. Squaring proves the formula.

Pair off the copies of $\epsilon$. The product of two is
the determinant of cross Kronecker deltas, by expansion on
basis vectors. Each removed pair of volumes therefore
contributes $c^2$ times a signed sum of matchings. Each
closed loop contributes $m$. With no volume left there is a
free symmetric pair or zero. With one left a self-contraction
vanishes, and in every surviving term all its legs propagate
to the free positions up to permutation. Consequently the
remaining $m$-tensor contributes an \emph{integral} multiple
of $L$ after discarding terms killed by wedging. The argument
does not treat the inverse form on $T$ as integral.

Finally
\[
 w_r(d_1\otimes\cdots\otimes d_k\otimes L)
                         =m!\det(B)\,\omega .
\]
This follows by expanding the alternating tensor in the
contracted and free positions, or by taking the determinant
of the map $D\to D^*$ in $H/T$. The tensor displayed is
itself allowed. Removing the input of length $m$ removes all
volumes, proving the last statement.
\end{proof}

\paragraph{The cutoff matters.}
At $k=2$ let $H$ be the orthogonal sum of a unit line, a
hyperbolic plane with basis $e,f$ and a unimodular complement
of rank $m-1$. At an odd prime $\ell>m+1$ take $d_1$ the
unit vector of square one and $d_2=e+(\ell^a/2)f$, $a>0$.
Here $\det B=\ell^a$. Theorem~\ref{main} applies since the
residual rank on $T$ is $m-1$. At length $m+1$ the input
$\iota_{d_1^\flat}\Omega$ is available. Wedge its product
with $d_1$ to obtain $(m+1)!\omega$, a unit multiple. Thus
the formula for several directions concerns the stated
cutoff, not every proper power.

\input{scale}
\section{The dyadic prime}
We first prove the case of a single fixed direction and even
complementary rank. This isolates the factor of two without
the estimates for general contraction graphs. Theorem~\ref{dyadfull}
then handles every rank covered by Section~2.
\subsection{One fixed direction}
\begin{theorem}\label{dyadic}
Suppose $\ell=2$, $D=R\nu$, $n=b(\nu,\nu)\ne0$ and $m$ is even.
Then
\[
 J_m(H,D)=
 \begin{cases}
 m!nR &\text{if the form on $\bar T$ is nonalternating},\\
 (m!/2)nR &\text{if it is alternating}.
 \end{cases}
\]
In the second line $n$ is a unit.
\end{theorem}
\begin{proof}
The radical of $\bar T$ has dimension at most one. In the
nonalternating case its nonsingular quotient has an orthonormal
basis. Split off unit lines until an alternating summand
remains. A unit line and a symplectic plane are three orthogonal
unit lines, using $u+e,u+f,u+e+f$ for $u$ the unit vector
and $e,f$ a symplectic pair. Thus the rank is at least
$m-1$ and Theorem~\ref{main} applies.

In the alternating case the rank is even, so the radical is
zero and $\bar\nu$ is anisotropic. Hence $H=R\nu\perp T$
integrally. In any invariant output in $r$ positions only
components with exactly one $\nu$ can survive. For an
integral invariant in $T^{\otimes m}$ write the rational
expression as $aL$ plus pairing terms. There exists an
integral reflection on $T$. Indeed some $x$ has norm twice
a unit, since otherwise polarization would force every
pairing to be even. The map
$y\mapsto y-2b(y,x)x/b(x,x)$ is integral and has determinant
$-1$. Subtracting its action extracts $2aL$, so $2a\in R$.
This bounds the top image even when allowing arbitrary
integral invariant outputs.

For attainment let $P_T$ be the inverse form on $T$ and $S$
the sum of all complete matching tensors made with $P_T$.
Modulo two its evaluation on covectors is alternating. For
equal arguments the terms pairing them vanish and the other
terms cancel in pairs. On a symplectic dual basis exactly one
matching survives. Hence $\bar S=\bar L$, the unique nonzero
alternating volume over $\F_2$. It follows that $(L+S)/2$
is an allowed input, with $w_m(S)=0$. Appending $\nu$ proves
attainment.
\end{proof}
For $H=\langle1\rangle\perp U$, $D=\langle1\rangle$ and $U$
the unimodular hyperbolic plane, the half-sum in the proof
is a simple tensor of two isotropic basis vectors up to sign
and order. It gives a unit in place of $2!$. Scaling a geometric
cup form by two or inserting an anti-invariant projector with
denominator two changes the integral operations, so the theorem
does not automatically compute a dyadic cycle image.

\input{dyad10}
\section{What the calculation implies for algebraic cycles}
Let $S$ be a complex projective K3 surface with involution $\iota$
negating $H^{2,0}$, $H=H^2(S,\zz)^-$ for the cup form and
$r=\operatorname{rank}H$. Its positive part is algebraic
by the Lefschetz divisor theorem. Suppose the negative divisor
lattice $D=\operatorname{NS}(S)\cap H$ has rank $k\ge1$,
and the transcendental space $T_\Q$ has dimension $m=r-k\ge3$
and Hodge endomorphism field $\Q$. Thus $D$ is primitive,
negative definite by the invariant ample class, and the Hodge
group on $T_\Q$ is $\mathrm{SO}(T_\Q)$ by Zarhin \cite{Za}.
For an integral class $z$ in degree $2r$ of $S^r$ define
\[
 a(z)\omega=w_r\big((1-\iota^*)^{\otimes r}z_{2,\ldots,2}\big),
 \qquad \bigwedge^r H=\zz\omega.
\]
The absolute value is intrinsic. K3 cohomology is torsion free,
so the indicated component is integral.

For an odd prime let $\mathcal C_\ell$ be the $\zz_\ell$-span
of integral algebraic classes in this degree. Define
$\mathcal D_{\ell,m}$ by starting with integral cycle classes
on $S^j$, $j\le m$, and allowing linear combinations over
$\zz_\ell$, exterior products on disjoint factors, permutations
and integration of two positions against the diagonal.
Keep degree $2r$ in $r$ positions. Refined pullback and
proper pushforward realize these operations by algebraic cycles.
Thus $\mathcal D_{\ell,m}\subset\mathcal C_\ell$.

\begin{proposition}\label{geom}
In general $a(\mathcal D_{\ell,m})\subseteq J_m(H_\ell,D_\ell)$
with the ideal of Theorem~\ref{scale}, where subscripts on
lattices denote extension to $\zz_\ell$. At unit scale we have
$a(\mathcal D_{\ell,m})\subset m!\det(B)\zz_\ell$.
If the rational volume of $T_\Q$ is algebraic on $S^m$, then
$\mathcal C_\ell/\mathcal D_{\ell,m}$ is finite. Given an
integral algebraic cycle class with $|a(z)|=K>0$, at unit scale this finite group
admits a cyclic quotient of order at least
\[
            \ell^{\max(0,v_\ell(m!\det B)-v_\ell(K))}.
\]
\end{proposition}
\begin{proof}
The full cohomology is unimodular for integration. Away from
two the involution splits it integrally and orthogonally,
so $H\otimes\zz_\ell$ is unimodular. In each original input
separate the K\"unneth components and then the two eigenspaces
in degree two. Positions outside the negative part have a
basis of rational Hodge classes integral at $\ell$, from
points, units and invariant divisors. Expand on that basis.
The remaining coefficients are integral invariant tensors in
at most $m$ positions. Indeed the rational coefficient tensors
are Hodge after twisting because the removed factors are Tate.
Tensoring their space with $\Q_\ell$ puts each coefficient
in the rational invariant subspace used above. Contracted
positive positions contribute integral scalars or zero. A free
positive position dies in the output, and on a negative one
$1-\iota^*$ contributes the unit two. Theorem~\ref{scale} applies.

Rationally all Hodge classes are generated by divisor, point,
unit, inverse pairing and $T_\Q$-volume tensors by the
orthogonal invariant theorem in arbitrary length. The inverse
pairing of $T_\Q$ is obtained from the diagonal by subtracting
the point terms and the divisor projector using the inverse
intersection matrix. Each of these generators has length at
most $m$. Under the algebraicity hypothesis the two submodules
therefore have the same rational span inside a finite free
module. The quotient is finite. Project it onto the quotient
of the two image ideals under $a$. The larger ideal contains
$K\zz_\ell$, and the smaller is contained in the indicated
principal ideal, giving the bound.
\end{proof}

\begin{proposition}\label{disjoint}
For $k=1$ write $D=\zz\nu$, $n=(\nu,\nu)$,
$g=\gcd\{(\nu,x):x\in H\}$ and $\Delta=|\det H|$.
For a positive integer $M$ suppose $M z$ is an integral sum
of permuted external products of integral Hodge classes on
disjoint proper blocks. Then $|n|/g$ divides $M a(z)$ and $g\mid\Delta$.
On compact subsets of a marked smooth polarized family
with the given involution there is a constant $C$ such that every such effective
cycle $Z$ with $a([Z])\ne0$ satisfies
$\deg Z\ge |n|/(M\Delta C)$.
\end{proposition}
\begin{proof}
Over the complex numbers simultaneous sign changes in any two
orthonormal coordinates kill every invariant exterior degree
of $T$ strictly between zero and $m$. Thus after wedging a
proper block only lengths $1,m$ can survive. Two singleton
blocks wedge to zero. The surviving factors are in $\zz\nu$
and $\bigwedge^m(H\cap\nu^\perp)$ since this orthogonal kernel
is primitive. The surjection $x\mapsto(\nu,x)/g$ on $H$
maps $\nu$ to $n/g$, giving index $|n|/g$ for their sum in
$H$. Also $\nu/g$ has order $g$ in $H^\vee/H$ by primitivity.
For the estimate use Poincar\'e duality to represent $a$ by
a smooth form in a differentiable local trivialization.
Its comass is bounded on a compact family for the metric of a
relative projective embedding. Integration on the regular
part of each component bounds its value by a constant times
its polarized volume, hence its degree. Sum with the effective
multiplicities and take a finite cover of the compact subset.
\end{proof}

\section{Simultaneous growth at seven positions}
Here is a family in which the lattice bound has consequences
at many primes on the same fibre. We give the geometric inputs
so that the application can be read independently.

\begin{theorem}\label{growth}
Consider the minimal resolutions of
\[
 w^2=(x-b_1)(x-b_2)(y-c_1)(y-c_2)
                  (x^2+t^2+y^2-xty-4)
\]
over the complex numbers. Take $b_1\ne b_2$, $c_1\ne c_2$,
all five parameters different from $\pm2$, and assume the
last factor misses the four grid corners. In any nonempty
analytic open and for any finite nonempty set $\Lambda$ of
odd primes there are Picard-sixteen fibres with
$\End_{\rm Hdg}(T)=\Q$ on which
\[
       \mathcal C_\ell/\mathcal D_{\ell,6},\qquad \ell\in\Lambda,
\]
are finite with cyclic quotients of arbitrarily large order
simultaneously. The growth assertion uses the rational
self-power theorem of the September preprint \cite{OAI}
only for one uniform class. The construction of the jumping
sequence, divisibility and finiteness on that sequence are
independent of this input.
\end{theorem}
\begin{proof}
The $(2,2)$ component has discriminant
$(t^2-4)(x^2-4)$ in $y$ and one node at infinity with tangent
cone $u^2-tuv+v^2$. Together with the four grid intersections
and eight transverse intersections on the lines this gives
thirteen ordinary nodes. Blow them up on $\PP^1\times\PP^1$
and take the double cover branched on the disjoint strict
transforms. This works in families since the nodes are finite
\'etale. The branch is twice the anticanonical class on the
blowup $R$. The canonical formula and
$\pi_*\mathcal O_S=\mathcal O_R\oplus K_R$ give K3 surfaces.
The invariant part equals the pullback of $H^2(R,\Q)$ by
finite-quotient averaging. Its form is
$U(2)\perp\langle-2\rangle^{13}$, with $U$ a hyperbolic plane.
The rational K3 lattice is $U^3\perp\langle-1\rangle^{16}$
because $E_8$ contains $D_8$ with finite index. Taking sums
and differences in each orthogonal pair and cancelling
the invariant part gives
\[
 W=H_\Q\simeq U^2\perp\langle-2\rangle^3
        \ \hookrightarrow\ U^2\perp\langle-1\rangle^4 .
\]
The last embedding appends a fourth line of square $-2$ and
reverses the basis change.

The period map to positive oriented planes in $W_\mathbb R$
is open. Indeed equal local marked periods determine the same
marked K3 by local Torelli \cite{Huy}. The two marked rulings
give complete pencils since for each ruling $F$ on $R$ the
extra summand of sections would come from $K_R+F$ of
intersection $-2$ with nef $F$. The map and its divisorial
branch are recovered up to changes of coordinates. The node
fixes infinity in each line, and the two branch values of
each projection of the normalized nodal component are
$\pm2$. Thus only finitely many coordinate choices remain.
The coefficient of $xy$ and the four lines then recover the
parameters up to finitely many choices. The map has discrete
local fibres between manifolds of dimension five, hence is
open by the local finite mapping theorem.

\paragraph{Uniform class.}
By \cite{OAI} the self-power Hodge assertion applies since
$T\subset W$. The determinant of $W$ is of type $(7,7)$
(the types have dimensions $1,5,1$). At each point there is
therefore an integral effective cycle on $S^7$ with nonzero
$a$, by clearing denominators and taking a component.
There is one absolute value $K>0$ available at every point.
Indeed use the countably many irreducible components of
relative Hilbert schemes for a fixed projective embedding.
For the flat universal family of subschemes of dimension
seven the fibrewise class of its fundamental cycle is locally
constant in the pulled-back cohomology local system. This
follows by restriction to smooth curves and compatibility of
cycle class with refined pullback, connecting points of a
component by chains of curves. Hence $|a|$ is constant there.
Images are closed by properness. Countably many proper closed
subsets cannot cover the smooth irreducible base over $\CC$,
so some component with nonzero value surjects. This argument
supplies no value for $K$.

\paragraph{A common sequence of jumps.}
In the open of periods choose a plane orthogonal to a rational
$x$ of square $-4$. For existence choose first a real vector
of that norm orthogonal to a given plane. The norm quadric
has a rational point in $U$ and is rational by projection
from that point, so rational points are dense on its real
locus (the omitted tangent section has empty interior).
Project the original plane orthogonally to the nearby
perpendicular and retain its orientation. Positivity persists.
Take $b>0$ integral with $bx\in H$. A rational isotropic
two-plane in $W$ meets $x^\perp$ in a nonzero vector, which
we scale to a primitive integral $u$. With
$N=\prod_{\ell\in\Lambda}\ell$ put
\[
 y_j=bN^j x+u,\qquad y_j^2=-4b^2 N^{2j}.
\]
The hyperplanes approach $x^\perp$. The primitive vectors
$\nu_j$ on these lines divide $y_j$ by integers prime to
$N$ since $u$ is primitive. In each nearby hyperplane
avoid all extra rational divisor loci and the eigenlines of
all nonscalar rational endomorphisms of $\nu_j^\perp$ in
$W$. Each exclusion is proper since the nonsingular period
quadric spans its ambient projective space and each nonscalar
matrix has its eigenlines in a finite union of proper linear
subspaces. Countability and Baire give the desired periods.
By openness they are realized within the specified parameter
open, with precisely the chosen negative divisor line and
scalar Hodge endomorphisms.

The rational lines of $\nu_j$ represent $-4$, also represented
by $(1,1,0)$ in the last ternary summand of $W$. By Witt
extension their perpendicular is
$U^2\perp\langle-4,-2\rangle$, which embeds in
$U^3\perp\langle-2\rangle$. Thus the published
Theorem 5.11 of \cite{Flo} supplies the rational algebraicity
of the sixfold volume on these fibres. Apply
Proposition~\ref{geom}. Its exponent is bounded below by
$2j+v_\ell(6!)+2v_\ell(b)-v_\ell(K)$ at every designated
prime. This proves simultaneous growth.
\end{proof}

\input{eight}
\input{dyadgeo10}
\paragraph{Scope.}
The orders concern quotients of integral algebraic classes
by operations on lower powers. The argument neither constructs
torsion in the quotient by all algebraic cycles nor computes
every elementary divisor. Which intermediate
lengths $m<j<m+k$ change the ideal? Which powers suffice
for the same image using integral algebraic cycles alone?
These two problems persist after the prime-two computation.

\section*{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XVII/}. The principal entry points are \path{Code/XVII/check.py}, \path{Code/XVII/dyad10.py}, \path{Code/XVII/negative10.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The companion \texttt{XVII/check.py} tests the exterior
normalization, the two-volume correction for nonunit scales,
partial matching ranks and the characteristic-two identity.
The independent coordinate calculation
\texttt{XVII/dyad10.py} constructs divided tensors without
splitting the ambient lattice integrally, wedges their free
positions and tests contractions.
The negative control \texttt{XVII/negative10.py} checks the
lost infinitesimal invariance if the third-line correction
in \eqref{dyadthree} is omitted. None of the tests enter
the proof.

\paragraph{Preparation.}
This research manuscript was prepared with OpenAI assistance for
independent mathematical review by the authors.

\end{document}

%% file: scale.tex
\subsection{All odd primes, including nonunit scale}
We can remove the rank hypothesis at odd primes. Keeping only a
single divided determinant in the next calculation would lose
a generator. In this subsection $\ell$ is odd and $a$ is the
power of $\ell$ generating the scale ideal $b(T,T)$. It also
generates the ideal of norms of $T$ by polarization.

\begin{theorem}\label{scale}
For every $m\ge2$ and $k\ge1$ as above,
\[
 J_m(H,D)=m!\det(B)
 \begin{cases}
 a^{-1}R,&m\text{ odd},\\
 a^{-1}R+2(m!)a^{-2}R,&m\text{ even}.
 \end{cases}
\]
This is an integral ideal. In particular the only nonunit
correction beyond the first divided volume occurs when $m$
is even and $v_\ell(a)>v_\ell(m!)$.
\end{theorem}

\begin{lemma}\label{allinputs}
The partial pairing tensors alone span a saturated submodule
at every $j\le m$. For $j=m$ a single additional generator of
$I_m$ is $(L-L_D)/a$. For $a=1$ set $L_D=0$. Otherwise choose
a basis $t_1,\ldots,t_m$ of $T$ oriented so that
$L=i_m(t_1\wedge\cdots\wedge t_m)$ and take
$L_D=i_m(e_1\wedge\cdots\wedge e_m)$ with $e_i\in D$
congruent to $t_i$ modulo $aH$.
\end{lemma}
\begin{proof}
We give the local test-vector argument, following the
partial matching method of \cite[Theorem A and \S6]{Osp}.
Modulo $\ell$ put $U=\bar D\cap\bar T$. Choose bases of both
spaces containing the same basis of $U$, with the remaining
vectors of $\bar T$ mutually orthogonal. This is possible by
diagonalization of its nonsingular quotient. In a putative
relation among partial matchings test a term with the maximal
number $p$ of pairs and prescribed singleton labels. Choose $p$
distinct basis vectors of $\bar T$ avoiding all radical vectors
used as labels. There are at least $m-(j-2p)\ge p$ available.
Use the metric covectors of these vectors at one end of the
respective pairs and dual covectors on their span at the
opposite ends. At the singletons use the prescribed duals on
$\bar D$ extended to vanish on the chosen vectors. This is
possible precisely because any chosen radical vector is absent
from the required labels.

Each first end must be paired, since it annihilates the labels.
It cannot meet another first end, by orthogonality, nor a
tested singleton, by construction. The duality tests force the
assigned partners. Maximality leaves only singletons, with the
prescribed labels. This kills the selected coefficient. Descend
on $p$ to conclude saturation as in Lemma~\ref{saturation}.

For the volume coefficient we use the norm-ideal method of
\cite{White}. A primitive $t\in T$ extends to a basis of $T$.
Evaluate an integral invariant at $b(t,-)$ and at covectors
on $H$ restricting to the remaining dual basis of $T$,
which exist by primitivity. The first slot annihilates
$D$ and pairs to zero with every other tested slot.
Consequently the coefficient of $L$ times $b(t,t)$ is integral,
since the change of basis contributes only a unit. Varying
$t$ shows the coefficient lies in $a^{-1}R$.

If $a$ is not a unit, the map $H\to T^*$ is surjective with
kernel $D$. It sends $t_i$ into $aT^*$, giving the desired
lifts $e_i$. Their reductions are independent even in $\bar H$,
so they extend to a basis of $D$. In particular $k\ge m$.
The divided difference is integral by congruence and fixed by
$G$. Subtract an integral multiple to leave a rational pairing
expression which is integral, hence in the saturated pairing
span. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scale}]
For $a=1$ use Lemma~\ref{allinputs} and the contraction proof
of Theorem~\ref{main}. For $a>1$ let $E$ be the direct summand
of $D$ spanned by the $e_i$. We have $b(E,D)\subset aR$.
Also $\det B$ is divisible by $a^m$ since the first $m$ rows
in this adapted basis have entries in $aR$.

Expand an arbitrary network in the integral generators of
Lemma~\ref{allinputs}. Remove inverse pairings by transmission,
discarding a free symmetric pair. A remaining connected
component with $v>0$ divided vertices has $e$ edges between
them, $h$ edges to fixed labels and $f=mv-2e-h$ free positions.
Here $e\ge v-1$. In expanding the divided vertices any
mixture of $L$ and $L_D$ in a connected component vanishes
by orthogonality. We may group free positions component by
component before wedging, keeping the permutation sign.

\emph{Components supported on $E$.} Each of the $e+h$
contractions contributes at least one factor of $a$. The
remaining denominator is at worst $a$ and is integral if
$e+h\ge v$. In the only other case $e=v-1,h=0$ there are
$f=(m-2)v+2$ open positions in a space of dimension $m$.
For $m\ge3$ this wedges to zero unless $v=1$. Thus for
$m\ge3$ the only possible denominator on this side comes
from an isolated vertex. Also a closed component contributes
an integral scalar.

\emph{Components supported on $T$.} Here $h=0$. For a closed
component the same contraction bound applies since
$e=mv/2\ge v$ and $b(T,T)\subset aR$. For positive $f$
the orthonormal calculation in Theorem~\ref{main} leaves
either a free symmetric pair or one alternating tensor $L$
up to scalar. In the latter case $f=m$, $v$ is odd, and
the multiplier is in
\[
               (\det A\det B)^{(v-1)/2} a^{-v}R.
\]
If $m\ge3,v\ge3$ this is integral since $m(v-1)/2\ge v$.
Hence again only an isolated vertex may have a denominator.

\emph{Combining the contributions.} For $m\ge3$ the
nonisolated components now yield integral labels, tensors
on $E$ and at most one surviving $T$-volume. A full wedge
requires exactly one $T$-volume, contributing $m!$ and the
index $\det B$ when combined with a basis of $D$. With zero
or one isolated vertex this gives the first ideal in the
statement. One isolated vertex followed by that basis of
$D$ attains its generator. If two isolated vertices occur,
their product contributes
\[
   a^{-2}\big(w_m(L)-w_m(L_D)\big)
         \wedge\big(w_m(L)-w_m(L_D)\big).
\]
For odd $m$ this is zero. For even $m$ only the two cross
terms survive. Their sum is $-2w_m(L)\wedge w_m(L_D)/a^2$.
Append the remaining $k-m$ basis vectors of $D$ to attain the
second generator up to sign. At least three isolated vertices
always give zero by repetition of an entire $m$-plane.

Finally, when $m=2$, the bound from counting edges gives
denominator at most $a$ for each component with two free
positions. A component with one free position must meet a
label and is integral on $E$. Any nonzero term of the full
wedge can use at most one two-position output on each of $E$
and $T$. The resulting coefficient is in $\det(B)a^{-2}R$.
Since $2$ is a unit, the two isolated vertices already
attain a generator. This proves the formula.
\end{proof}

\paragraph{A family detecting the second generator.}
Take $H=U^m$ and $D$ spanned by $p_i+(a/2)q_i$ for hyperbolic
bases $p_i,q_i$. Then $B=aI_m$ and $T$ has Gram matrix
$-aI_m$. For even $m$ and $\ell>m$ the answer is
$a^{m-2}R$, whereas one divided volume with labels gives only
$a^{m-1}R$. For odd $m$ and $\ell>m$ the answer remains
$a^{m-1}R$. This difference concerns integral tensor
operations and requires no choice of a surface.

%% file: dyad10.tex
\subsection{The dyadic image in all ranks}
\label{sec:alltwo}
We now work over $R=\zz_2$, with fraction field $K=\Q_2$.
Return to the notation of Section~2. For this subsection write
$a=2^s$ for the positive power of two generating the scale
$b(T,T)$, allowing $s=0$, and $n$ for the power of two
generating the norm ideal
\[
                 \sum_{t\in T} b(t,t)R=nR .
\]
In particular $n$ is a norm-ideal generator for the
\emph{perpendicular} lattice. The identity
$2b(x,y)=b(x+y,x+y)-b(x,x)-b(y,y)$ gives $n=a$ or $n=2a$.
The latter case occurs precisely when $b|_T/a$ is alternating
after reduction modulo two.

\begin{theorem}\label{dyadfull}
For every unimodular symmetric $H$ over $\zz_2$ and primitive
$D$ nondegenerate over $K$, with ranks as in Section~2,
\[
 J_m(H,D)=m!\det(B)
 \begin{cases}
    n^{-1}R,& m\ \text{odd},\\
    n^{-1}R+2(m!)n^{-2}R,&m\ \text{even}.
 \end{cases}
\]
The second summand strictly enlarges the first ideal precisely
when $m$ is even and $v_2(n)>1+v_2(m!)$. In particular the
formula at all primes has the same shape when written with
the norm ideal. Inputs of lengths strictly less than $m$
give zero in top exterior degree.
\end{theorem}

The proof occupies the rest of the subsection. The input
saturation and norm test follow the methods of
\cite[Theorems A and D]{Osp} and \cite{White}. We give the
construction for a general unimodular ambient form, which may
have odd norms. The additional issue is to bound integral
contractions of many copies of a divided tensor. Expanding
the Pfaffian correction separately at every vertex can
introduce a spurious loss of a power of two per vertex. We
track that loss explicitly, including the small ranks.

\paragraph{Removing unimodular fixed directions.}
Let $d$ be the dimension of the radical of $\bar T$, using
the original form $b$. As $\bar T=\bar D^\perp$, the radicals
of $\bar T$ and $\bar D$ coincide. Lift a basis of a nonsingular
complement of the radical in $\bar D$ to obtain a unimodular
sublattice $D_0\subseteq D$. Then
\[
 H=D_0\perp H_1,\qquad D=D_0\perp E,\qquad
 \operatorname{rk}E=d,\qquad \operatorname{rk}H_1=m+d,\qquad
 b(E,E)\subseteq 2R .
\]
The equality $E=D\cap H_1$ follows by projecting along $D_0$.
The determinant of the form on $E$ generates the same ideal
as $\det B$. Also $T=E^\perp$ inside $H_1$.
For a tensor on $H$, expand each slot in this direct sum and
write each $D_0$ position in a fixed integral basis. The
coefficients on the remaining positions are integral invariants
on $H_1$ of no greater length. A contraction between the
summands vanishes, and a contraction in $D_0$ contributes
an integral scalar. A top wedge requires exactly
$\operatorname{rk}D_0$ surviving $D_0$ slots. Conversely,
append its basis to any top output on $H_1$. This proves
equality of the image ideals under this reduction.

In what follows use $H$ for $H_1$ and $E$ for the remaining
fixed lattice, so $0\le d\le m$ and $\bar E\subseteq\bar T$.
We allow $d=0$, with empty determinant one. Denote a basis of
$T$ by $t_1,\ldots,t_m$ and its unnormalized alternating tensor
by $L$. Denote the inverse form tensor of the reduced ambient
lattice by $P$. As in Section~2, the wedge of a basis of $T$
and one of $E$ has index ideal $\det(B)R$ in $H$. Thus
coefficients computed in the rational splitting $T_K\perp E_K$
are multiplied by this index ideal at the very end.

\begin{lemma}\label{dyadpair}
In every length $j\le m$ the partial pairings made from $P$
and basis labels of $E$ span a saturated free submodule,
with the displayed partial pairings as basis. At length $m$
the coefficient of $L$ in any integral invariant, written
rationally as $cL$ plus partial pairings, satisfies $cn\in R$.
\end{lemma}
\begin{proof}
Choose a complement to $\bar E$ in $\bar T$ with its
nonsingular induced form. It contains a list of at least
$\lceil(m-d)/2\rceil$ independent pairwise orthogonal
vectors. For an alternating form take one vector per
symplectic pair. Otherwise use an orthonormal basis as in
the proof of Theorem~\ref{dyadic}. These vectors need not
themselves have nonzero norms.

Suppose a dependence modulo two has a term with a maximal
number $p$ of pairs. Let $\beta$ be the number of distinct
basis labels used at its $j-2p$ singletons. We have
\[
       2p+2\beta\le j+d\le m+d .
\]
Consequently we can select $p$ independent mutually orthogonal
vectors from the list and the unused radical basis vectors.
Put their metric covectors at one end of each pair.
At the other ends use covectors dual on the selected span.
At singleton positions put the prescribed duals of the
basis labels, extended by zero on that span. The extension
exists since the intersection of the span with $\bar E$
uses only unused labels. Each first end must pair, cannot
pair to a first end or a singleton test, and therefore forces
its partner. Maximality leaves only the specified singletons.
This isolates every coefficient with $p$ pairs. Descending
in $p$ gives independence, and reducing a putative minimally
cleared denominator proves saturation. This is the test-vector
method of \cite[\S6]{Osp} in the reduced lattice.

The rational description follows from the same orthogonal
invariant theorem as in Lemma~\ref{saturation}. For the
norm test of \cite{White}, take a primitive $t\in T$ as
the first vector in a basis of $T$. Evaluate at $b(t,-)$
followed by extensions to $H$ of the other dual basis
covectors. The extensions exist since $T$ is primitive.
Every partial pairing vanishes at this tuple and $L$ evaluates
to $b(t,t)$ times a unit. Primitive vectors generate the
same norm ideal as all vectors by scaling. This proves
the assertion.
\end{proof}

\paragraph{The one additional integral input.}
We construct $U$ with coefficient $1/n$ on $L$. By
Lemma~\ref{dyadpair}, $U$ and the partial pairings then
generate the full input lattice at length $m$. At smaller
lengths only the partial pairings occur. All divisions in
the construction define a single integral input.

If $n=a=1$, take $U=L$. If $a>1$ then $d=m$. In that
case let $G=(b(t_i,t_j))=aC$ and choose $h_i\in H$ with
$b(t_i,h_j)=\delta_{ij}$ using primitivity and unimodularity.
Put
\[
       e_i=t_i-\sum_j G_{ij}h_j,\qquad
       Z=(b(h_i,h_j)).
\]
These $e_i$ lie in $E$ and form a basis by reduction
modulo two, since $e_i\equiv t_i\bmod aH$. Write
$L_E=i_m(e_1\wedge\cdots\wedge e_m)$. The Gram matrix on
$E$ in this basis is
\begin{equation}\label{dyadgram}
                   -G+GZG .
\end{equation}
If $n=a>1$, take $U=(L-L_E)/a$.

For $n=2a$ we use a symmetric pairing tensor $P'$ obtained
from $P$ by subtracting a symmetric integral tensor on $E$.
Thus the contraction operator $F$ of $P'$ using $b$ is
self-adjoint, equals the identity on $T$, preserves $E$,
and is the identity modulo two on $E$. This last fact uses
$b(E,E)\subseteq2R$. Its restriction to $E$ is therefore
an automorphism of the lattice. The following choices ensure
the required parity even for an odd ambient form.

\emph{Case $a=1$, $n=2$.} Write $m=d+2q$, where $q\ge1$,
and choose a symplectic basis for a complement $V$ of
$\bar E$ in $\bar T$. Choose vectors $\bar h_i$ dual under
the form to a basis $\bar e_i$ of $\bar E$ and perpendicular
to $V$. In the coordinates $\bar e_i,\bar h_i$ the Gram
matrix of $V^\perp$ is
$\left(\begin{smallmatrix}0&I\\I&\bar Z\end{smallmatrix}\right)$
and its inverse is
$\left(\begin{smallmatrix}\bar Z&I\\I&0\end{smallmatrix}\right)$.
Choose any symmetric lift of the block $\bar Z$ to subtract
from $P$ in the $e_i\otimes e_j$ coordinates. We obtain
\[
 \overline{P'}=P_V+
       \sum_i(\bar e_i\otimes\bar h_i+\bar h_i\otimes\bar e_i),
\]
where $P_V$ is the inverse on $V$. Take $K_0$ to be the sum
over all choices of $d$ slots, in their increasing order,
and all perfect matchings of the other $2q$ slots, placing
$i_d(e_1\wedge\cdots\wedge e_d)$ in the chosen slots and
a copy of $P'$ in every pair. For $d=0$ the empty tensor is
one. Modulo two, this is alternating. On two equal arguments
a pair joining them vanishes, as do terms using both in the
alternating $d$-tensor. All other terms cancel in pairs by
swapping the arguments. On tuples of distinct dual basis
vectors, all $d$ duals to the $e_i$ must occur in the chosen
slots. No dual to an $h_i$ can then contribute. The remaining
dual basis on $V$ gives one surviving perfect matching. This
proves $\bar K_0=\bar L$ and we put
\[
                         U=(L-K_0)/2.
\]
Every term of $K_0$ has a symmetric pair, so $w_m(K_0)=0$.

\emph{Case $a>1$, $n=2a$.} Here $C$ is alternating modulo
two. Use the $e_i,h_i,Z$ already chosen and set
\[
 P'=P-\sum_{i,j} Z_{ij}e_i\otimes e_j .
\]
The $e_i,h_i$ form a basis by their Gram matrix modulo two,
and the same block calculation gives
$\overline{P'}=\sum_i(\bar e_i\otimes\bar h_i+
\bar h_i\otimes\bar e_i)$. Define
\[
 R_0=\sum_{i<j} C_{ij}\,
   i_{m-2}(e_1\wedge\cdots\widehat e_i\cdots
                    \widehat e_j\cdots\wedge e_m).
\]
The hats denote omissions. Let $K_1$ be the sum over the
choices of two slots of $P'$ in those slots and $R_0$ in
the other slots in increasing order. Then
\begin{equation}\label{dyadcorrection}
    (L-L_E)/a\equiv K_1\pmod2,\qquad
    U=(L-L_E-aK_1)/(2a).
\end{equation}
To check the congruence expand the signed inclusion of
$\bigwedge_i(e_i+a\sum_j C_{ij}h_j)$. Terms with two or more
replacements vanish after division by $a$ and reduction.
Diagonal replacements vanish because $C_{ii}$ is even.
For $i<j$ the two possible replacements have the same
coefficient modulo two. With the other $m-2$ labels fixed,
the two missing positions contain the symmetric sums of
$h_j,e_j$ and of $h_i,e_i$. On the right, the terms
$h_l,e_l$ for $l\notin\{i,j\}$ repeat a label already
present and cancel by exchanging its two occurrences.
This gives exactly the same sum. Thus $U$ is integral,
and $w_m(K_1)=0$. All these corrections belong to the
rational partial pairing span. The constructions implement
the first-order and bordered Pfaffian methods in
\cite{White}.

\paragraph{Networks and the target valuation.}
We call a copy of $U$ a vertex and a contraction of two
positions an edge. Expand all inputs in the integral
generators just constructed. Chains of $P$ transmit and a
closed chain contributes an integer. A free $P$ dies under
the exterior quotient. A label attached to $U$, or an edge
from a vertex to itself, yields an integral invariant in
fewer than $m$ positions. Replace it by the integral partial
pairing expression. This decreases the number of divided
vertices, so repetition terminates.

Any connected component with at most $m$ free positions
is itself an integral input and can be replaced as a whole.
After these replacements it suffices to consider two
possibilities.
\begin{enumerate}
\item All components are labels and isolated $U$'s.
\item There is one connected component with $v\ge2$ vertices
and $f=m+t$ free positions, $1\le t\le d$. Only $d-t$
free labels can accompany it. Indeed the total available
length is $m+d\le2m$, and a component with fewer than
$m$ remaining positions contributes only labels upon
wedging.
\end{enumerate}
In the first case one $U$ and all fixed basis labels give
$m!\det B/n$ up to a unit. For two $U$'s one needs $d=m$,
hence $a>1$. Their exterior product vanishes in odd degree.
In even degree its two cross terms give
$-2(m!)^2\det B/n^2$ up to orientation. When $a=1$ the
second ideal in the statement is already contained in the
first because $n\mid2$. This proves attainment and the
lower-length assertion.

In the second case put $z=v_2(m!)$. We prove that the
coefficient after the final wedge, \emph{before} the index
factor $\det B$, has valuation at least $z-v_2(n)$.
This is stronger than necessary when the second ideal is
larger. For $m=2$ the second case is impossible, since a
connected graph on $v$ bivalent vertices has at most two
free positions. Henceforth $m\ge3$.

If $n=a$ each term on a connected component is supported
entirely on $T$ or entirely on $E$, since a contraction
between them vanishes. It wedges to zero in degree $f>m$.
We may therefore assume $n=2a$.

Expand the correction terms and first follow all chains of
$P'$ within a fixed term. A closed chain contributes an
integral trace. A chain ending in two free positions is
symmetric since $F$ is self-adjoint, hence dies under wedging.
A chain from a tensor position to a free position acts by
a power of $F$. Between two tensor positions it gives
$b(x,F^j y)$ for some $j\ge0$. Thus $T$ and $E$ remain
orthogonal, and on $T$ these chains act without modification.
On $E$ the modified forms retain the divisibility of the
pairing. If the original form there is divisible by $a$,
their reductions after division by $a$ are all equal,
since $F\equiv1\bmod 2$ on $E$.

We will repeatedly use the following fact about the $l$
copies of $L$ in such a term. The free $T$ positions must
number exactly $m$ to contribute to the top wedge with
the fixed labels. Pair off the alternating tensors over
an orthonormal basis as in Theorem~\ref{main}. If $l$ is
even there is a symmetric free pair or zero. For $l$ odd
the surviving $T$ tensor, before the denominators of the
vertices, is an integral multiple of
\begin{equation}\label{dyadTcost}
                   (\det G)^{(l-1)/2} L ,
\end{equation}
up to terms containing a symmetric free pair. Here $G$
is the Gram matrix of the chosen basis of $T$. Indeed
each removed pair gives precisely this determinant factor
once, and the remaining Kronecker contractions give integer
loop factors and signs. The $T$ wedge contributes the full
factorial $m!$. This calculation uses rational splitting
only to count the coefficients, and does not use an integral
inverse form on $T$.

\paragraph{Unit scale and nontrivial norm.}
Assume $a=1$, $n=2$. Then $d\le m-2$. There is no second
case if $d=0$. Set $b_0=v_2(\det G)$. The $d$-dimensional
radical gives $b_0\ge d$. In fact the determinant valuations
on $E$ and $T$ agree by unimodularity and the index formula
above. Suppose $l$ vertices supply $L$ and $h=v-l$ supply
the correction $K_0$. The latter supply $dh$ labels in $E$
before the chains are followed. Exactly $t$ survive, so
there are $(dh-t)/2$ pairings between them, each even.
In particular $h\ge1$. For each correction vertex let $q_i$
be the number of its $d$ labels reaching the exterior
quotient. Then $\sum_i q_i=t$. On wedging, if the paths
to the free positions act by different powers of $F$,
one cannot simply extract $q_i!$. The following weaker
bound suffices.

\begin{lemma}\label{dyadfree}
Suppose $q$ open positions of an alternating tensor on $E$
are sent to the exterior quotient after applying powers
of $F$ that can differ among the positions. The resulting
coefficients are divisible by $2^{\lfloor q/2\rfloor}$.
The divisibilities multiply for disjoint such blocks.
\end{lemma}
\begin{proof}
First expand the other positions in a basis. In the open
positions the alternating tensor is a sum of signed inclusions
of basis wedges. Pair up the open positions in each block.
In the signed sum group the permutations into orbits under
independent exchanges at those pairs. For a pair receiving
$x,y$ the combined factor after the wedge, up to a common
sign, is
\[
        F^i x\wedge F^j y-F^i y\wedge F^j x .
\]
This is zero modulo two since both maps reduce to the
identity. Every orbit gives a product of these factors and
the possible unpaired vector. The argument works over the
integral lattice on the uncontracted positions, so it also
applies after factoring out the divisibilities of internal
edges.
\end{proof}

After setting aside the $m!$ from the $T$ positions and
before dividing by $2^v$, the available valuation for $d\ge3$
is at least
\[
 \begin{aligned}
 b_0(l-1)/2+(dh-t)/2+\sum_i\lfloor q_i/2\rfloor
    &\ge d(l-1)/2+(d-1)h/2\\
    &\ge l-1+h=v-1 .
 \end{aligned}
\]
This proves the required bound.

For $d=2$ we have $t=2$. The two-position alternating
labels at the $h$ correction vertices are joined in cycles
and one open path. After dividing each internal $E$ pairing
by two, all its matrices agree modulo two with one symmetric
matrix $C_0$. The alternating label matrices agree with the
same matrix $J_0$ modulo two. On the open path the two
terminal actions reduce to the identity. The resulting
two-position tensor therefore has a matrix reducing to
\[
                   J_0 C_0 J_0\cdots C_0 J_0 .
\]
It is symmetric modulo two by transposition, so its exterior
image is even. Adding this factor to the $h-1$ internal
pairings and to $b_0(l-1)/2$ gives at least $v-1$.

\emph{One radical direction.}
Let $d=1$ and write $E=R e$. We have $m$ odd and $t=1$.
If $b_0\ge2$ we have $h$ odd and the valuation before
$2^v$, omitting $m!$, is at least
$b_0(l-1)/2+b_0(h-1)/2\ge v-2$.
For $b_0=1$ we will instead use integrality. The last
factor of two in both cases comes from summing the
possible locations of $e$.

Let $Y\in H^{\otimes(m+1)}$ be the integral output of
the component. For $1\le i\le m+1$ put
\[
 Q_i=(-1)^{m+1-i}\operatorname{ins}_i(e,L),
\]
where $\operatorname{ins}_i$ inserts $e$ at position $i$
without changing the order of the other positions. Thus
$w_{m+1}(Q_i)=w_m(L)\wedge e$. Over $K$ write the part
changing sign under reflection of $T$ as $\sum_i c_iQ_i$.
Indeed there can be only $m$ positions in $T$ carrying
a determinant, with one remaining $E$ position. The other
terms involve only pairings and labels and have zero top
wedge. In the preceding expansion the bound $v-2$ for
$b_0\ge2$ applies to each $c_i$ before dividing by $2^v$.
Indeed terms with a free symmetric pair have zero
reflection-odd part in this length, and with the surviving
$E$ position fixed, \eqref{dyadTcost} computes the coefficient
before the $T$ wedge. Thus $4c_i\in R$ when $b_0\ge2$.

Choose $t\in T$ of norm twice a unit. Its reflection
is integral on $H$ and fixes $E$. Subtracting the reflection
of $Y$ gives the integral tensor $2\sum_i c_i Q_i$.
Choose $x\in H$ with $b(x,e)=1$. Write
$e=t_m+b(e,e)x$, so $t_m\in T$ is primitive because
$b(e,e)$ is even. Complete $t_m$ to a basis of $T$.
Since $H=T\oplus Rx$ as modules, the duals of this basis
extend by zero on $x$. Changing the basis only rescales
all coefficients by a common unit. Testing the integral
difference at the dual of $x$ in position $i$ and the
other $m$ basis duals elsewhere gives $2b(e,e)c_i\in R$.
Hence $4c_i\in R$ also for $b_0=1$.

Use the dual of $t_m$ twice, at $i$ and $j$, and the
remaining basis duals in order elsewhere. Only $Q_i,Q_j$
survive, with opposite signs by the insertion convention.
Thus $2(c_i-c_j)\in R$ for all $i,j$. Since $m+1$ is even,
$2\sum_i c_i\in R$. Multiplying by $m!$ proves the required
valuation $z-1$ for this last unit-scale case.

\paragraph{Even scale and twice the scale as norm.}
Now $a=2^s$, $s\ge1$, $n=2a$, and $d=m$. Use the three
terms of \eqref{dyadcorrection}. Let $l$ be the number of
$L$ vertices, $x$ the number of $L_E$ vertices and $y$
the number of $K_1$ vertices. Thus $v=l+x+y$. Each of
the $y$ vertices supplies one $P'$ and an alternating
$(m-2)$-tensor on $E$. At a surviving term $l$ is positive
and odd. The number of internal pairings on $E$, after
transmitting $P'$, is
\[
                     \frac{mx+(m-2)y-t}{2}.
\]
Each contributes $s$ to the valuation by
\eqref{dyadgram}. Also $v_2(\det G)\ge ms$. Before the
wedge, the denominators contribute $s(l+x)+v$ to the
cost. Let $w$ be a lower bound for the extra valuation of
the exterior output on $E$ after dividing each internal
pairing there by $a$. Using \eqref{dyadTcost}, the valuation
in excess of the target $z-s-1$ is at least
\begin{align}
 &\frac {ms(l-1)}2+
       \frac{s(mx+(m-2)y-t)}{2}-s(l+x)-v+s+1+w\notag\\
 &\hspace{25mm}=\frac{s((m-2)(v-1)-t)}{2}-(v-1)+w .
 \label{dyadexcess}
\end{align}
Connectedness gives at least $v-1$ edges in the original
component and therefore
$m+t\le mv-2(v-1)$, or $t\le(m-2)(v-1)$.
For $m\ge5$ apply Lemma~\ref{dyadfree} to the $x+y$
alternating tensors, obtaining $w\ge(t-x-y)/2$. In
\eqref{dyadexcess} we can decrease $s$ to one and use
$x+y\le v-1$. The excess is at least $(m-5)(v-1)/2\ge0$.

\emph{The four-dimensional perpendicular.}
Let $m=4$. Then $t=2$ or $4$. We claim $w\ge t/2$.
For this assertion work with the normalized pairings on
$E$, which all agree modulo two with a symmetric matrix by
the chain calculation. Open positions are transformed by maps
equal to the identity modulo two.

Here $R_0$ in \eqref{dyadcorrection} is an alternating
two-tensor. Replace it at all of its occurrences in the
chosen term by the same generic alternating four-by-four
matrix $J$, with six independent variables above the
diagonal. Keep the pairings and terminal maps fixed.
For the chosen basis orientation, the signed sum of the
three complete pairings of four positions using $J$ equals
$\operatorname{Pf}(J)L_E$. Indeed evaluation on distinct
basis duals gives
$J_{12}J_{34}-J_{13}J_{24}+J_{14}J_{23}$ up to permutation
sign and evaluation on repetitions gives zero. Thus after
multiplication by $\operatorname{Pf}(J)^x$ one may replace
each volume vertex on $E$ by a signed sum of products of
two $J$ vertices. Every resulting graph consists of cycles
and $t/2$ open paths with two free positions each. Exactly
as for $d=2$ above, each open path has a symmetric matrix
modulo two, hence contributes a factor two upon wedging.
This proves coefficientwise divisibility by $2^{t/2}$
after the multiplication. Since $\operatorname{Pf}(J)$ is
nonzero modulo two in the polynomial ring, multiplication
by its power does not change the minimum coefficient
valuation. This follows by dividing by that minimum power
and reducing in the polynomial domain over $\F_2$. We may
therefore remove the multiplier and specialize $J$ to $R_0$,
even if this specialization is singular modulo two.
The claim follows. Substitution in \eqref{dyadexcess}
gives $(s-1)(v-1-t/2)\ge0$.

\emph{The three-dimensional perpendicular.}
Here $\bar C$ is a nonzero alternating matrix of size three,
so it has rank two. We will keep its radical direction
separate in the contractions.
Split off a unimodular plane for $C$ by taking two vectors
pairing to a unit. Choose the basis so that
\[
            G=a(C_2\perp [c]),\qquad
             C_2\in\mathrm{GL}_2(R),\quad c\in 2R .
\]
The reduction of $C_2$ is the off-diagonal exchange matrix.
We can choose the dual lifts $h_i$ with $h_1,h_2$ orthogonal
to $h_3$. Indeed $e_3=t_3-ac h_3$ is in $E$ and
$b(e_3,h_3)$ is a unit, so subtract suitable multiples of
$e_3$ from $h_1,h_2$. The new lifts retain their required
pairings with $T$. We have an orthogonal sum
\[
 H=H'\perp H'',\quad
 H'=\langle t_1,t_2,h_1,h_2\rangle_R,\qquad
 H''=\langle t_3,h_3\rangle_R .
\]
These vectors constitute a basis by reduction. Set
$T'=\langle t_1,t_2\rangle_R$, $E'=\langle e_1,e_2\rangle_R$.
Their Gram matrices are $aC_2$ and $aC'_2$ respectively,
with $C'_2=-C_2+aC_2Z_2C_2$ by \eqref{dyadgram}, where
$Z_2$ is the first two-by-two block of $Z$. In particular
$\bar C'_2=\bar C_2$. The scalar $c$ is nonzero by nondegeneracy. Put $\rho=v_2(c)\ge1$.
The lines $Rt_3,Re_3$ are orthogonal and their respective norms
are $ac$ and $ac(-1+ac Z_{33})$. Thus both norms have valuation
$s+\rho$.

Let $P'_4$ denote the inverse form tensor on $H'$ minus
$\sum_{i,j\le2}(Z_2)_{ij}e_i\otimes e_j$.
In rational coordinates on $T'\perp E'$, its two blocks
after multiplication by $a$ are
\[
                  C_2^{-1},\qquad
                  (C'_2)^{-1}-aZ_2 .
\]
For this case use the following choice of $U$ from the outset,
including in the reduction to connected components. Write
$J=t_1\otimes t_2-t_2\otimes t_1$ and
$J'=e_1\otimes e_2-e_2\otimes e_1$. Let $\operatorname{cyc}$
denote summation over the three cyclic rotations of the slots.
Put
\begin{equation}\label{dyadthree}
\begin{aligned}
  Q&=c^{-1}(t_3^{\otimes2}-e_3^{\otimes2})\otimes e_3,\\
  U&=\frac{1}{2a}\operatorname{cyc}
       \left(J\otimes t_3+(aP'_4-J')\otimes e_3+Q\right).
\end{aligned}
\end{equation}

\emph{Invariance.}
The two alternating parts give $L-L_E$ in the numerator.
Let $P_T$ denote the inverse form tensor on $T_K$.
The symmetric two-tensor in the remaining terms is
\[
 aP'_4+c^{-1}(t_3^{\otimes2}-e_3^{\otimes2})
       \ \in\ aP_T+ E_K^{\otimes2}.
\]
Indeed its $T'$ block is $C_2^{-1}$ and its $t_3$ block is
$c^{-1}$. Each of the remaining blocks lies in the fixed
space. Hence $U$ is invariant under the full special orthogonal
group of $T_K$. The $t_3$ block is essential here, since the
group can mix $T'$ and $Kt_3$. The symmetric terms have zero
exterior image.

As a check on this point, take $a=c=2$, $C_2$ the
hyperbolic plane and $Z=0$. Omitting $Q$ would preserve
the exterior image. For the infinitesimal isometry
$X(x)=b(t_3,x)t_1-b(t_1,x)t_3$, the missing cyclic
correction has derivative with coefficient $1$ at
$t_1\otimes t_3\otimes t_3$. Indeed $Xt_3=4t_1$,
$Xe_3=0$ and $e_3=t_3-4h_3$. Two rotations contribute
$4$ each before division by $2ac=8$. The tensor without
the correction therefore has derivative coefficient $-1$
and fails invariance.

\emph{Integrality.}
We have $t_3\equiv e_3\bmod 2aH$ and
$(J-J')/a$ reduces to $\overline{P'_4}$ by the two-position
version of the first-order calculation in
\eqref{dyadcorrection}. Indeed the diagonal entries of
$C_2$ are even and its off-diagonal entry is odd. This proves
divisibility by $2a$ for the sum of the first two terms in
parentheses. For the last term use $t_3=e_3+ac h_3$ to get
\[
 \operatorname{cyc}(Q)
 =2a\,\operatorname{cyc}(h_3\otimes e_3\otimes e_3)
   +a^2c\,\operatorname{cyc}(h_3\otimes h_3\otimes e_3).
\]
Here the two linear replacements have the same cyclic sum.
Since $2\mid ac$, this too is divisible by $2a$. It follows
that $U$ is an integral invariant with coefficient $1/(2a)$
on $L$. By Lemma~\ref{dyadpair} it generates with the partial
pairings, as required.

\emph{Expansion of a connected component.}
At each of its $v$ vertices choose either the first two terms
inside the cyclic sum of \eqref{dyadthree}, with one fixed
rotation, or the entire $\operatorname{cyc}(Q)$. Call the
first type a plane vertex and the second a line vertex.
Write $p$ for the number of line vertices. Each plane vertex
has two $H'$ positions and one $H''$ position. All three
positions of a line vertex are in $H''$. At such a vertex
remove the common scalar $1/c$ from the cyclic sum. The
remaining three-position tensor has precisely the following
coefficients in the rational basis $t_3,e_3$ of $H''_K$.
\begin{itemize}
\item Every ordering of $t_3,t_3,e_3$ has coefficient one.
\item The triple $e_3,e_3,e_3$ has coefficient $-3$.
\end{itemize}
Thus a labeling is permitted exactly when its number of
$t_3$ labels is even, and every permitted coefficient is odd.

In a nonzero term edges respect $H'$ and $H''$ by
orthogonality. The plane vertices with their $H'$ edges
form paths and cycles, including a one-vertex path if both
positions are free. Every such component is entirely in
$T'$ or entirely in $E'$. Since the external labels lie in
$E$, a surviving top wedge requires one open $T'$ path with
two free ends and either zero or one open $E'$ path. It
also requires exactly one free $t_3$ and at most one free
$e_3$. Write $g$ for the number of open $H'$ paths and
$h$ for the number of free $H''$ positions. We have
$g,h\in\{1,2\}$ and $f=2g+h$. The two edge counts are
\[
  \#\{\text{$H'$ edges}\}=v-p-g,\qquad
  \#\{\text{$H''$ edges}\}=(v+2p-h)/2 .
\]
Indeed there are $2(v-p)$ positions in $H'$ and
$(v-p)+3p$ in $H''$.

Remove the factor $a$ from each $H'$ edge and $ac$ from
each $H''$ edge. The latter edges join equal labels and
their remaining pairings are $1$ or $-1+acZ_{33}$, both
units. Apart from the common vertex denominators $2a$ and
the extra $c$ at the $p$ line vertices, all matrices are now
integral in the rational splitting. Every open $H'$ path
gives at least one additional factor two on taking its
exterior image. Here is the exact check. On $T'$ the two
possible matrices before contraction are
\[
    J_*=\begin{pmatrix}0&1\\-1&0\end{pmatrix}
       \quad\text{and}\quad C_2^{-1},
\]
corresponding to $t_3$ and $e_3$ at that vertex. Between
them the normalized metric is $C_2$. Reversing a matrix
at a vertex may change the sign of $J_*$ only. The identities
\[
  (J_*C_2)^2=-\det(C_2)I,\qquad C_2^{-1}C_2=I
\]
show that an open path is symmetric and has zero exterior
image if the number of $J_*$ vertices is even. Otherwise
its exterior coefficient is twice a unit. A closed $T'$
path has even trace, since $J_*C_2$ has trace zero.
On $E'$ the only possible matrix is
$(C'_2)^{-1}-aZ_2-J_*$ or its transpose. Its entries are
even by reduction modulo two. A closed $E'$ path gives
an even scalar and an open $E'$ path of length at least
two vertices gives at least two factors of two.

As $z=v_2(3!)=1$, the target is $-s$ before the index
factor. After including the $p$ extra denominators $c$,
the excess valuation supplied so far is at least
\begin{align*}
 &s(v-p-g)+(s+\rho)(v+2p-h)/2+g-(s+1)v-\rho p+s\\
 &\qquad=s(v-g)+(s+\rho)(v-h)/2+g-(s+1)v+s\\
 &\qquad=\frac{(\rho-1)(v-h)}{2}
       +\begin{cases}
          (s-1)((v+1)/2-g),&h=1,\\
          (s-1)(v/2-g)-1,&h=2.
        \end{cases}
\end{align*}
The cancellation of $p$ uses the two additional $H''$
positions and two fewer $H'$ positions at every line vertex.
Connectedness of the original trivalent graph gives
$f\le v+2$, and $v\ge2$ gives $v\ge h$. This suffices
if $h=1$. If $h=2$ then $v\ge2g$, so only one further
factor of two can be needed.

\emph{The final factor when $h=2$.}
If there is a closed $H'$ path or a nonsingleton open $E'$
path, this factor was just proved. Otherwise there is one
open $T'$ path, possibly accompanied by a single $E'$
vertex with two free $H'$ positions. In the latter case
its $H''$ position is paired, since otherwise the entire
vertex would be isolated in a connected graph with $v\ge2$.
Fix the plane and line vertices, the rotations at the plane
vertices and the assignments of the $H'$ paths to $T',E'$.
We pair the surviving labelings of the $H''$ positions.

To do this, form the graph of $H''$ edges, representing
each free $H''$ position by an edge to a new terminal vertex.
The original line vertices are trivalent in this graph
and each plane vertex has degree one. A labeling assigns
$t_3$ or $e_3$ to each edge, since the two ends of a
contracted edge carry identical labels. Exactly one of
the two terminal edges must carry $t_3$. Each component
containing a terminal also contains a plane vertex on
the $T'$ path. Otherwise its only possible plane vertex
would be the singleton $E'$ vertex. Such a component
would have no $H'$ edge to the rest of the original
graph, contradicting connectedness and the existence of
the $T'$ path.

Choose the following paths in the $H''$ graph independently
of its labels.
\begin{enumerate}
\item If the two terminals are in the same component,
choose a simple path between them.
\item If they are in distinct components, choose a simple
path from each terminal to a plane vertex on the $T'$ path
in its own component.
\end{enumerate}
Interchange $t_3$ and $e_3$ on every edge of the chosen
path or paths. Every internal vertex of such a path is a
line vertex and has exactly two toggled labels, so its
parity rule is preserved. No label at the $E'$ vertex
changes. On the $T'$ path the number of $J_*$ matrices
changes by an even integer, since either zero or two of
its vertices are affected. Its exterior coefficient thus
remains twice a unit whenever it was nonzero. The two
terminal labels exchange places. This gives a fixed-point-free
involution on the surviving labelings.

After removing the factors counted in the estimate, the
paired terms agree modulo two. In fact all line vertex
coefficients and normalized line pairings are units, the
$T'$ exterior coefficients divided by two are units, and
the possible $E'$ coefficient is unchanged. The order
of the free basis vectors changes at most the sign.
Consequently every paired sum supplies the missing factor
of two. This completes the proof of Theorem~\ref{dyadfull}.
\hfill$\square$

\paragraph{What this closes.}
Theorem~\ref{dyadfull} settles the lattice image for the
specified input lengths, including arbitrary odd ambient
forms and degenerate reduction modulo two. It does not
permit division after a contraction. In particular an
integral eigenspace of a geometric involution may have
nonunimodular form, and an involution projector may cost
a denominator. One must track both when passing from the
lattice ideal to a subgroup of algebraic classes.

\subsection{Integral images under a final linear map}
Here is a version allowing a nonunimodular output and a
noninvertible projector. We specify the final map on lattices
before performing any rational splitting. Revert to the
original unimodular source $H$ and fixed part $D$. Let
$\psi:H\to V$ be an integral linear map to a free $R$-module
of rank $m+k'$, with $k'\ge0$. Assume
\[
 V_K=\psi(T_K)\oplus\psi(D_K),\qquad
          \dim\psi(T_K)=m.
\]
No isometry hypothesis is required. Write
$F_D=\psi(D)$ and $M_\psi=[V:\psi(T)+F_D]$.
Define $J_{m,\psi}$ by the operations of Section~2 at the
source, keeping $m+k'$ free positions and applying $\psi$
in every surviving position before the exterior quotient.

When $a>1$, use the lifts $e_1,\ldots,e_m$ of the proof of
Theorem~\ref{dyadfull} after removing the unimodular fixed
part. Let $\mathfrak c_\psi\subseteq R$ be the ideal of
the coordinates of $\psi(e_1)\wedge\cdots\wedge\psi(e_m)$
in $\bigwedge^m F_D$. This is the ideal of the maximal
$m$-row minors, zero if $k'<m$. Use $\mathfrak c_\psi=0$
if $a=1$.

\begin{corollary}\label{dyadpush}
The exact exterior image satisfies
\[
 J_{m,\psi}=m! M_\psi
 \begin{cases}
      n^{-1}R,&m\ \text{odd},\\
      n^{-1}R+2(m!)n^{-2}\mathfrak c_\psi,&m\ \text{even}.
 \end{cases}
\]
In particular the ideal is independent of all choices in
the construction of the lifts.
\end{corollary}
\begin{proof}
The decomposition $H=D_0\perp H_1$ used above expresses
each network as a sum of networks on $H_1$ and independent
integral labels in $D_0$, with integral scalar factors.
Apply exterior products before $\psi$, since taking exterior
powers commutes with linear maps. More than $m+d$ positions
in $H_1$ thus vanish. Any term surviving in top degree on
$V$ needs exactly $m$ positions in $T_K$ and $k'$ in $D_K$.
A connected component with more than $m$ open positions
leaves fewer than $m$ positions in $H_1$ outside it, hence
only labels after wedging. In the proof of
Theorem~\ref{dyadfull} the bounds for this component were
obtained on its $T$-volume times its exterior tensor on
$E$, before filling the remaining slots. Equivalently one
can wedge it with all complementary basis labels of $E$
to test each such coefficient. They lie in $m!n^{-1}R$.
The other free labels map into $F_D$. The exterior product
of the images of a basis of $T$ and a basis of $F_D$
costs exactly $M_\psi$.

With only isolated vertices remaining, one $U$ and lifts
of a basis of $F_D$ attain the first generator. Two $U$'s
in even degree contribute the cross term from
Theorem~\ref{dyadfull}, with the additional wedge of the
$m$ displayed images in $F_D$. Completing with arbitrary
basis vectors there realizes precisely the indicated minor
ideal. This also proves choice independence of the resulting
sum of ideals, without asserting that its second summand
alone is intrinsic.
\end{proof}

%% file: eight.tex
\section{An even-rank correction on a K3 family}
The seven-slot application has unit scale at odd primes. We
show why the second generator in Theorem~\ref{scale} matters
in a related geometry. Change the nodal $(2,2)$ component
to a general smooth curve in the complete system. Retain the
two vertical and two horizontal lines, with transverse crossings
and no triple points.

\begin{theorem}\label{eightcase}
Fix any nonempty finite set of odd primes $\Lambda$ and
positive integers $j_\ell$ for $\ell\in\Lambda$. In every
nonempty complex parameter open there are fibres of Picard
number $18$ with $\End_{\rm Hdg}(T)=\Q$, $m=k=4$, and
simultaneously
\[
 v_\ell(\det B)=4j_\ell,\qquad
 v_\ell(b(T,T))=j_\ell,\qquad
 J_4(H_\ell,D_\ell)=\ell^{2j_\ell+2u_\ell}\zz_\ell ,
 \qquad u_\ell=v_\ell(4!).
\]
One divided determinant with fixed labels gives valuation
$3j_\ell+u_\ell$. Using the uniform input of \cite{OAI}, the
finite groups $\mathcal C_\ell/\mathcal D_{\ell,4}$ admit
cyclic quotients of orders at least
$\ell^{\max(0,2j_\ell+2u_\ell-v_\ell(K'))}$ for a single
$K'>0$ independent of the prescriptions and the open.
\end{theorem}
\begin{proof}
There are twelve nodes. The calculation of Theorem~\ref{growth}
gives $W=H_\Q\simeq U^2\perp\langle-2\rangle^4$ of rank eight.
The local period map has rank six somewhere in each open.
Indeed the branch parameters have dimension twelve, namely
four lines and the projective system of dimension eight.
As before two ruling classes on a fixed marked surface
recover the branch up to the coordinate group of dimension
six and finitely many choices. A fibre of the local marked
period map has dimension at most six by local Torelli.
The rank theorem at a maximal rank point gives the assertion.
Choose a submersive chart.

Fix the split rational subspace $T_0=U^2$ of $W$. At every
designated prime $H_\ell$ is unimodular by the involution
splitting. Its determinant is in the square class of $16$.
Thus $H_\ell$ is integrally isometric to four hyperbolic
planes. Indeed the two reductions have equal dimension and
discriminant over the odd residue field and hence are
isometric. If a lifted basis has Gram matrix $B_0+\ell^h C$
instead of $B_0$, multiply on the right by
$1-\ell^h B_0^{-1}C/2$ to correct modulo $\ell^{h+1}$.
Iteration gives the integral identification.

In a hyperbolic basis $p_i,q_i$, $1\le i\le4$, put
$\epsilon=(1,1,-1,-1)$ and $a=\ell^{j_\ell}$. The four
vectors $p_i+\epsilon_i a q_i$ span a primitive sublattice
with Gram matrix $2a\,\operatorname{diag}(\epsilon)$.
Their perpendicular has basis $p_i-\epsilon_i a q_i$.
The first rational local space is split, so a local
orthogonal transformation carries $T_0$ to it by Witt
extension. We can take determinant one by precomposing
with a reflection in $T_0$. Only the image subspace
matters. All transformations in the left translate
$\mathrm{SO}(H_\ell)g_\ell$ of this choice $g_\ell$ produce
the same local lattice invariants. This is an open condition.

At the real place choose a determinant-one isometry taking
a fixed oriented positive plane of $T_0$ into the chart,
adjusting the determinant on its perpendicular if necessary.
Approximate all the chosen isometries by one rational
isometry $g$. Explicitly, factor each into an even number
of reflections by Cartan--Dieudonn\'e, padding shorter
lists by equal pairs. Approximate the vectors simultaneously
at all specified places by rational vectors, using weak
approximation coordinatewise. The nonisotropic conditions,
the required chart and the local lattice conditions are open.

In the resulting chart of the period subdomain for $gT_0$
avoid all extra divisor loci and nonscalar endomorphism loci
as in Theorem~\ref{growth}. This gives transcendental space
$gT_0$ with the required endomorphisms. The integral
transcendental and negative divisor lattices are primitive
intersections with the two rational spaces. Localization
therefore gives the prescribed lattices up to isometry.
The two valuations of Theorem~\ref{scale} are $3j_\ell+u_\ell$
and $2j_\ell+2u_\ell$. Since $u_\ell\le1\le j_\ell$ the
second realizes the minimum, including equality at
$\ell=3,j_3=1$.

Rationally $T_0\simeq U^2$, so \cite[Theorem 5.11]{Flo}
gives algebraicity of the fourfold volume. The full
anti-invariant space is rationally
$U^2\perp\langle-1\rangle^4$. The countable Hilbert argument
with \cite{OAI} supplies an integral cycle of constant
absolute nonzero exterior coefficient $K'$ on the eighth
power. Taking the quotient of image ideals as in
Proposition~\ref{geom}, with the calculated smaller image
bound, proves the assertion. There is no claim that a
divided input of length four is an integral cycle.
\end{proof}

For example $\ell=5$ gives valuations $3j$ and $2j$.
At $\ell=3$ the two valuations are $3j+1$ and $2j+2$.
Thus the factorial matters even within one geometric family.

%% file: dyadgeo10.tex
\section{Dyadic cycle bounds and simultaneous growth including two}
\label{dyadgeo}
Return to the geometric notation of Proposition~\ref{geom}.
Define $\mathcal C_2$ and $\mathcal D_{2,m}$ by the same
operations on integral algebraic classes as for odd primes.
The two involution eigenspaces need not split integrally.
We therefore retain every divisor in the source, including
invariant ones.

\subsection{The full K3 lattice as source}
Set
\[
 \Lambda_S=H^2(S,\zz_2),\qquad
 N=\operatorname{NS}(S)\otimes\zz_2,\qquad
 T=N^\perp\subseteq\Lambda_S,\qquad V=\Lambda_S^- .
\]
Here $N$ is primitive by the Lefschetz divisor theorem,
$\Lambda_S$ is unimodular by Poincar\'e duality, and $T$
has rank $m$. Since the invariant classes are algebraic,
$T\subseteq V$. Write $D_-=N\cap V$, of rank $k$. Let
\[
 \psi=1-\iota^*:\Lambda_S\longrightarrow V,\qquad
 F_N=\psi(N),\qquad M_\psi=[V:2T+F_N].
\]
Then $2D_-\subseteq F_N\subseteq D_-$ and the restriction
to $T$ is multiplication by two. In particular
\begin{equation}\label{dyadindex}
 M_\psi=2^m [V:T+D_-]\,[D_-:F_N].
\end{equation}
Indeed $T$ and $D_-$ are disjoint, so the smaller indices
multiply. Let $n$ generate the norm ideal of $T$ at two.
Let $\mathfrak c_\psi$ be the minor ideal of
Corollary~\ref{dyadpush} for this source and map.

\begin{proposition}\label{dyadcycle}
Under the hypotheses of Proposition~\ref{geom} on the
surface and Hodge group the exterior coefficient of the
lower powers satisfies
\[
 a(\mathcal D_{2,m})\subseteq J_{m,\psi}=m!M_\psi
 \begin{cases}
   n^{-1}\zz_2,&m\ \text{odd},\\
   n^{-1}\zz_2+2(m!)n^{-2}\mathfrak c_\psi,&m\ \text{even}.
 \end{cases}
\]
This is an equality for the construction allowing all
integral Hodge tensors on the full second cohomology in
input lengths at most $m$. If the rational $T$-volume is
algebraic, $\mathcal C_2/\mathcal D_{2,m}$ is finite.
If also an integral cycle has nonzero absolute coefficient
$K$, this finite module maps onto a cyclic group of order
at least
\[
            2^{\max(0,v_2(J_{m,\psi})-v_2(K))}.
\]
\end{proposition}
\begin{proof}
Separate only the K\"unneth summands of degrees zero, two and
four. Outside degree two the unit and point positions contribute
integral scalar pairings or zero. In degree two each integral
input is in the saturated lattice of invariants on $\Lambda_S$
for the group fixing $N$ pointwise and acting by the special
orthogonal group on $T$. This uses the same rational Hodge
group calculation as in Proposition~\ref{geom}. To identify
the full input lattice, take the intersection of the rational
invariant subspace with integral Betti tensors and extend
scalars to $\zz_2$. The intersection commutes with this base
change, since it is the kernel of a matrix of rational linear
equations after clearing denominators and $\zz_2$ is flat
over $\zz$. Thus no extra integral Hodge inputs arise after
completion. The contractions in degree two use exactly the
unimodular form on $\Lambda_S$. The final map is precisely
$\psi$ at every open slot. Apply Corollary~\ref{dyadpush}.
For finiteness, rationally the proof of
Proposition~\ref{geom} is unchanged. The quotient of the
two image ideals gives the asserted cyclic quotient.
\end{proof}

\subsection{Jump sequences}
\begin{theorem}\label{dyadgrowth}
In Theorem~\ref{growth} the finite set of primes may include
two. In Theorem~\ref{eightcase} one may retain all prescribed
odd-prime conditions and simultaneously make the order of a
cyclic quotient at two arbitrarily large. In both statements
the uniform algebraicity input and its role are unchanged.
The local divisibilities and the construction of the periods
use no such input.
\end{theorem}
\begin{proof}
\emph{Seven positions.}
Use $y_j$ in Theorem~\ref{growth} with the product of the
chosen primes including two. The same primitive $u$ protects
the valuations at all those primes. Let $\nu_j$ be the
primitive negative divisor obtained there. Its squared norm
has valuation at least $2j+2$ at two. In a fixed marking
let $\delta=v_2(\det V)$, using the cup product. For a
primitive $\nu_j$, the generator $g_j$ of the ideal
$b(\nu_j,V)$ satisfies $v_2(g_j)\le\delta$ by the
discriminant group argument of Proposition~\ref{disjoint}.
The kernel of $b(\nu_j,-)/g_j$ is $T$, hence
\[
 v_2([V:T+\zz_2\nu_j])=v_2(b(\nu_j,\nu_j))-v_2(g_j).
\]
The valuation of the norm ideal of $T$ stays bounded.
Indeed complete a basis of the primitive rank-six $T$ to a
basis of $V$. Each permutation term in the resulting
seven-by-seven Gram determinant uses at least five entries
of the six-by-six $T$ block. If its scale has valuation $s$
then $\delta\ge5s$ and $v_2(n)\le1+\lfloor\delta/5\rfloor$.
In this case $\mathfrak c_\psi=0$ since $k=1<m$. By
\eqref{dyadindex} and Proposition~\ref{dyadcycle} the
valuation of $J_{6,\psi}$ tends to infinity. The same
uniform class $K$ used at the odd primes now gives growth
also at two.

\emph{Eight positions.}
We need growth at two while retaining the rational split
four-space used in Theorem~\ref{eightcase}. We do not assume
the ambient integral form to be split at two. In the rational
identification
\[
         W=U_1\perp U_2\perp\langle-2\rangle^4
\]
use hyperbolic bases $p_i,q_i$ and orthogonal negative
basis vectors $z_1,\ldots,z_4$. Denote their $\zz_2$-span
by $V_0$. The actual lattice $V$ in the period chart satisfies
$2^bV_0\subseteq V\subseteq 2^{-b}V_0$ for some fixed
integer $b\ge0$. For an integer $j\ge1$ put
\[
 R_j=(U_1)_{\Q_2}\perp
      \langle p_2+2^{2j}q_2,z_1\rangle_{\Q_2}.
\]
The two last norms are $2^{2j+1}$ and $-2$. Thus this
space is split, since dividing the first vector by $2^j$
makes the binary form hyperbolic. In $V_0$ the sum of its
primitive intersection and that of its orthogonal complement
has index $2^{2j+1}$. Indeed in $U_2$ the sum is generated
by $p_2\pm2^{2j}q_2$, and all other coordinates are present.
Writing $A_0$ for that sum and $A$ for the corresponding
sum in $V$, we have
\[
 2^bA_0\subseteq A\subseteq2^{-b}A_0,\qquad
 v_2([V:A])\ge 2j+1-16b .
\]
For the inequality compare lattice covolumes in the basis
of $V_0$. Scaling a rank-eight lattice by $2^b$ changes
its determinant of basis vectors by $2^{8b}$. Moreover
$2^b(p_1+q_1)\in V\cap R_j$, so the valuation of the
norm ideal on this intersection is at most $2b+1$.

By Witt extension at two, a local isometry sends the standard
split four-space to $R_j$. As in Theorem~\ref{eightcase},
precompose with a reflection preserving that standard space
if necessary to give determinant one. The left translate by
the determinant-one stabilizer of $V$ is open and preserves
both computed bounds. Include this open together with all
the prescribed odd-prime opens in the simultaneous reflection
approximation of Theorem~\ref{eightcase}. The real period
chart and the countable avoidance step are unchanged.
The resulting fibre has $\End_{\rm Hdg}(T)=\Q$ and rational
transcendental form $U^2$. Hence the rational finiteness
input remains available and all prescribed odd-prime
conditions are preserved.

At two, \eqref{dyadindex} gives
$v_2(M_\psi)\ge 4+2j+1-16b$. In
Proposition~\ref{dyadcycle} both generator valuations grow
without bound, since $v_2(n)\le2b+1$ and the minor ideal
is integral. The same uniform $K'$ works for all these
periods. This proves the claim.
\end{proof}

\paragraph{What remains open for cycles.}
The computed ideal uses the full integral Hodge input
lattice. Whether its image can always be attained by
integral algebraic inputs on the given powers requires a
separate cycle construction. The growth proof only needs
the inclusion of Proposition~\ref{dyadcycle}. It gives no
complete list of elementary divisors of the geometric
quotient and no claim of integral Hodge surjectivity.